\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}

\newcommand{\E}{Erd\H{o}s}
\newcommand{\vl}{\mathcal L}
\newcommand{\br}[1]{\langle #1\rangle}
\title{A weighted three-frequency bound for a cube-full\\successor of a powerful integer}
\author{Xiru An \quad \small\href{https://github.com/dawncx0825}{dawncx0825}}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that no positive powerful integer has a cube-full successor. We apply the absolute spectral height inequality to Hotta's degree-24 map.
At 2, reading the two layers at the middle of three frequencies constrains both outer evaluations of the same column. We retain this improvement with a positive weight on a short rational line. This gives a cutoff of $2^{90}$ for \E{} problem 366. A separate integer computation excludes all $4\,968\,455\,889$ possible successors in this range. Using zero weights on the same short rows gives $2^{95}$, and a refinement in the appendix gives $2^{88}$.
\end{abstract}
\section{Statement and prior work}
Call a positive integer $k$-full if each prime dividing it divides it to order at least $k$. This includes $1$.
\begin{theorem}\label{thm}
There is no positive integer $n$ such that $n$ is $2$-full and $n+1$ is $3$-full.
\end{theorem}
The order is essential in \cite{problem}, as $8,9$ illustrates.
We use the unrestricted spectral comparison of OpenAI \cite[Theorem 3.3]{O} as stated. The proof below is a deduction from that preprint, whose foundational argument we have not independently verified. The finite verification is computer assisted.

Hotta \cite[Sections 8--9]{H} gives the cover and order profile. DeLise \cite{D} proposed the two-frequency argument and a cutoff $2^{98.65}$, already within Jain's reported $10^{31}$ search \cite{J}. We follow his local organization and give a derivation with a common shifted column. We also use the quartic coordinates of \cite{A} to simplify the local computations. That manuscript gives a different cutoff and a residual search above $10^{31}$. Both authors describe their results as conditional. Our changes concern the joint estimate, its compatibility with a positive short weight and the resulting smaller independent search.

\section{The comparison on the fiber}
Put $X=n+1$ and first suppose $X>2^{90}$. Take
\[
 T=U^6,\quad f=(T-1)(T-9)^3,\quad g=-64T^3,\quad F(U)=f-Xg.
\]
The identities $f-g=(T^2+18T-27)^2$ and
$f'g-fg'=-64T^2(T-9)^2(T^2+18T-27)$ (derivatives in $T$) show that the 24 roots are distinct. The indices over zero are one at the six centers above $T=1$ and three at the six above $T=9$. Over one there are twelve centers of index two, and over infinity the indices at zero and infinity are $18,6$.
In a common finite Galois field containing all roots and a primitive cube root $\zeta$, put
\[
 r(U)=(1-U,\zeta-\zeta^2U),\quad P_U=[r(U)],\quad \rho=\zeta-\zeta^2.
\]
Rationality of $P_U$ forces $|U|=1$ by solving for $U$ in the coordinate ratio, hence $64X\le 2000$. Thus every mark is nonrational.

Use a real determinant-one metric matrix with row Gram matrix
$\frac2{\sqrt3}\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)$.
The constant rows $(1,\zeta),(1,\zeta^2)$ are orthogonal with squared norm $\sqrt3$. For $\omega^3=1$ the primitive flags at $P_\omega$ are, up to sign, $(0,1),(1,-1),(1,0)$, and for $\omega^3=-1$ they are $(2,-1),(1,1),(1,-2)$. Their respective heights are
$S_j=\frac12\log 2+\frac{2j-1}{4}\log 3$ for $j=0,1$.
Both are positive. Complete each primitive row $\alpha$ to an integral unimodular basis $\alpha,\beta$.

Normalize $v(p)=1$ and write $n_v$ for the ratio of local to global degree.
Since $F$ is monic the original row has content
$\delta_v(U)=\min(v(1-U),v(\rho))$ by subtraction. The identity
$\det(r(U),r(\omega))=\rho(\omega-U)$ up to sign gives contact
\begin{equation}\label{contact}
 v(U-\omega)+v(\rho)-\delta_v(U)-\delta_v(\omega).
\end{equation}
When positive this equals $v(t)$ in the primitive chart $[\alpha+t\beta]$, since the leading coordinate after removing content is a unit.

Set $L=4.64,\ a=1.38,\ b=3.35$. Let $o$ be the sum of the indicators of $[1,L)$ and $[a,b)$. Write
\[
 dR(z)=dz/z^2,\quad R=1-1/L+1/a-1/b,\quad \lambda=(1/a-1/b)/R.
\]
All decimals used as input are exact. At a place over $p$ write the actual flag weight as $w\log p$. It vanishes at primes not dividing $2X$. Denote the integrated pivot sum of \cite[Section 2.1]{O}, before scalar subtraction, by $D_v^0$. Put
\[
 H_v(U)=\delta_v(U)+D_v^0/(R\log p)-w h(\alpha)/R.
\]
Apply \cite[Theorem 3.3]{O} separately with each $P_U$ constant on the support. The flag height cap is inactive. Divide by $R$, move the full scalar subtraction to the right and sum. With $\mathfrak m$ denoting logarithmic Mahler measure we get
\begin{align}
 \sum_p\log p\sum_{v\mid p}n_v\sum_U H_v(U)
 &\le \mathfrak m(F)+6\log3+24\Phi \notag\\
 &\quad+\tfrac12\sum_U\log(1+\min(|T|,|T|^{-1})^{1/3}).\label{global}
\end{align}
Indeed every embedding permutes the roots, the squared norm is $\sqrt3(1+|U|^2)$, and $\mathfrak m(F)=\sum_U\log^+|U|$. This explains the single occurrence of the content on the left. Here $2R\Phi=C_P+D_++\sum_p C_p^0$ in the notation of \cite{O}, with positive reflection sign as an upper bound. The scalar term is independent of the flag weights and the order of the readings.

On the unit circle $|f|\le2000$, so Jensen's formula gives $\mathfrak m(F)\le\log(64X+2000)$. Put $r=2000/(64X)$. The root equation gives $|T|^3\le r$ for $|T|\le1$ and $|T|^{-1}\le r$ otherwise, dividing by $|T|^4$ in the latter case. Since $r<680^{-9}$, the total excess in \eqref{global} over $\log(64X)+6\log3+24\Phi$ is bounded by $r+12r^{1/9}<.018$.

\section{Joint readings}
We use \cite[Section 2]{O} and the first-order calculus of \cite[Sections 4.3--4.4]{B}.
Write $A=W(\mathcal O_{\mathbb C_p^\flat})$, with evaluation $\theta$, Frobenius $\varphi$, $\xi=p-\br p$ and $\theta_i=\theta\varphi^i$. Brackets are Teichm\"uller lifts from compatible roots. We have $\ker\theta=\xi A$. For integral algebraic $t$ write its unique algebraic lift in $A[1/p]/(\xi^2)$ as $\widetilde t=\br t+\xi F_t$ and put $\partial t=\theta F_t$. Changing bracket changes $\partial t$ by a multiple of $t$ in $\mathcal O_{\mathbb C_p}$.
With $v(t)\ge c\ge0,\ v(\partial t)\ge h,\ h\le c$, the isolated pivot sums at $x=zw$ in units of $\log p$ have lower bounds
\[
 I_1(x;c)=x/2-(x-c)_+,\qquad I_2(x;c,h)=\min(x,h,2c-x)
\]
by \cite[Lemma 2.4]{O}. Restricting the input to earlier kernels preserves lower bounds.

\begin{lemma}\label{joint}
Suppose the flag and coordinate $t$ are fixed along a frequency orbit and $v(t)\ge c$, $v(\partial t)\ge-D$ with $c,D\ge0$. Assume $zw\le c$ at every order-two slot. Use baselines $I_1$ and $-D$ for orders one and two. In units of the highest slot the following savings hold for a pair $u,pu$:
\[
\begin{array}{c|l}
11\ (w=0)&\min(1,c)\\
12&\min(1,c+D)\\
21&\min(1,c+pD)\\
22\ (p=2,\ D\le1)&\min(1,c+2D)+D .
\end{array}
\]
For $22$ with $D=0$ and $2uw\le1$ add $uw$ to the last bound.
For a triple $u,2u,4u$ of orders $121$ with $4uw\le1$, the savings for $(c,D)=(3/4,1),(1,1/2),(1,0)$ are at least $3,3,3-4uw$, respectively.
\end{lemma}
\begin{proof}
A slot $z=p^iu$ has relative measure $p^{-i}$ at base $1\le u<p$. For rational shifts use the common column $y$ in \cite[Section 2.1]{O} with
$\alpha y=QY,\ \beta y=Q^{-1}Z$, where $Y,Z\in A$ and $Q$ is a bracket of valuation $uw/2$.
Changing a primitive representative by a unit leaves pivots unchanged on the preceding kernels. Transport by $\varphi^i$ takes $\varphi^{-i}\xi$ to $\xi$ and the lift at $\theta_i$ to the lift of the same $t$ at $\theta$, by uniqueness. With subscripts denoting transport, the row reads
\[
 Q_i\big(Y_i+\br t Q_i^{-2}Z_i+\xi F_t Q_i^{-2}Z_i\big).
\]
Nonzero brackets are units in the thickening since their evaluations are nonzero. We retain the actual shift $Q_i$, of evaluated valuation $x/2$, throughout.

At an order-two slot, $\br t Q_i^{-2}\in A$ by division of compatible roots. In the first kernel the sum of the first two terms in parentheses belongs to $\xi A$. After dividing by $\xi$ its evaluation is integral. Put $e=-v(\partial t)$, allowing $-\infty$, and $d=\max(-x,e)$. If $v(\theta_i Z)\ge r_0$, the second pivot is at least
\[
 x/2+\min(0,r_0-e-x).
\]
Thus these two layers save at least $D-d$ with $r_0=0$. In their joint kernel the last term after division cannot have negative valuation. The first equation then gives
\[
 v(\theta_i Z)\ge x+d,\qquad v(\theta_i Y)\ge c+d.
\]
The signed lower endpoint $-x$ matters when $\partial t$ has positive valuation.

At a neighboring frequency $kz$, $k=p$ or $1/p$, the valuation of either evaluated entry of depth $q$ is at least $\min(1,k,kq)$. Indeed reduction modulo $p$ gives
$\min(1,v(\theta_i Y))=\min(1,p^iv^\flat(Y\bmod p))$, and likewise for $Z$. With $h_0=\min(1,k)$ the first reading there gains over $I_1$ at least
\begin{align*}
 &\min\{h_0,k(c+d),c-kx+\min(h_0,k(x+d))\}+(kx-c)_+\\
 &\hspace{20mm}\ge\min\{h_0,k(c+d),c+kd\}.
\end{align*}
This gives $\min(1,c+d)$ for the lower neighbor in units of the transmitting slot, and $\min(1,c+pd)$ for the upper neighbor in upper units. Reading both layers first therefore proves $12$ and $21$ after adding $D-d$ and $p(D-d)$ respectively. For $11$ read the lower slot first and use $v(\theta_0Y)\ge c$ in its kernel.

For $22$ read both lower layers first. In the upper slot $r_0=\min(1,2(x+d))\ge d\ge e$. Its second reading is at least $-x$, adding $D$. If $D=0$ and $2x\le1$, then $-x\le d\le0$ and $r_0=2(x+d)$. The extra saving is at least $\min(2x,r_0-d)\ge x$.

For $121$ read the middle layers first with $x=2uw$, then both endpoints. The second endpoint still satisfies the bound obtained on the larger kernel. In highest units the saving is at least
\[
 2(D-d)+2\min(1,c+d)+\min(1,c+2d).
\]
This is concave on $[-x,D]$, with endpoint values $2D+3c-2x$ and $3$ for the listed cases. Since $2x\le1$ the claims follow. All orders used respect the internal order of each slot. Continuity of the pivots \cite[Lemma 2.2]{O} extends the bounds to real shifts, by approximation from below.
\end{proof}

\section{The local arithmetic}
We recall the precision needed in differentiation. Write $\vl(t)=\partial t/t$. Products and quotients obey the logarithmic rule modulo integral error by choosing compatible brackets. Sums of integral terms obey the ordinary rule modulo integral error, since the difference of the corresponding bracket sums lies in $\ker\theta$. If all summands have valuation at least $q$, the error has valuation at least $q$ by factoring a common element of that valuation and using the product rule. In particular $\vl(p)$ has valuation $-1$ and unramified integers have integral first coefficient by differentiating a separable residue equation. In a tame field of index $e_0$ an integral element $t$ satisfies
\begin{equation}\label{tame}
 v(\partial t)\ge\max(v(t)-1,1/e_0-1).
\end{equation}
Indeed after unramified enlargement use the integral power basis of $p^{1/e_0}$ and differentiate its powers. Separating the uniformizer power from a unit gives the logarithmic bound. These rules agree with \cite[Section 2.1]{H}. They apply in a field containing the element alone.

Define $w_0=.423,\ w_1=.278$ and
\[
 g_j=R^{-1}\left(\int_1^L I_{o(z)}(w_j z;1,2/3)\,dR(z)-w_j S_j\right)
\]
with the last argument ignored in order one. We verify below that
\begin{equation}\label{g}
 3(g_0+g_1)>s=1.17183,\qquad g_0<.274,\quad g_1<.118,\quad\Phi<-.3289.
\end{equation}
The deficit at a place is $s v(X)-\sum_U H_v(U)$.

\subsection{Primes at least five}
All roots are units. The centers over zero and one are distinct modulo $p$ since the discriminant of $T^2+18T-27$ is $432$ and its values at $0,1,9$ are $-27,-8,216$. Outside $X(X-1)$ the roots are unramified by the derivative identity. Over zero or one put $m=v(X)$ or $v(X-1)$ respectively. At an unramified center $\omega$ of index $e_0$, write the equation as $Y^{e_0}h(Y)=p^m u$ with $Y=U-\omega$, $u,h(0)$ units. Substitution $Y=p^{m/e_0}Z$ gives $e_0$ simple nonzero residue roots after unramified enlargement. Hensel's lemma and \eqref{tame} give $v(\partial Y)\ge m/e_0-1\ge0$ by fullness. Thus any integral chart with unit denominator gives nonnegative gain at zero weight. This also covers the unramified case.

At the six simple points above zero use the corresponding flags instead. The chart has contact $m$ by \eqref{contact}, and first coefficient of depth at least $m-1\ge2m/3$. Homogeneity at weight $mw_j$ gives $mg_j$ per point. There are three of each type. Hence every deficit here is nonpositive.

\subsection{Quartics and the prime two}
We use a reciprocal form of the calculation in \cite[Sections 2 and 4]{A}. Set $q=3/U^3$, so $q^2=9/T$. Direct substitution and expansion give
\[
 (q^2-1)^3(q^2-9)=-64Xq^2,\qquad
 q^4-6q^2-8\sigma q-3=0,\qquad \sigma^2=1-X .
\]
Both signs of $\sigma$ occur, with four roots each, and each $q$ has three preimages. We keep the original $U$ for heights and row contents.

At 2 write $m=v(X)$. All $q$ are units. If $m=0$, then $v(\sigma)\ge1$ by fullness of $X-1$ and $v(\partial\sigma)\ge v(\sigma)-2\ge-1$ by logarithmic differentiation. Put $u=q-1$. The equation
\[
 u^4+4u^3-8(1+\sigma)(u+1)=0
\]
gives $v(u)=3/4$ by its Newton polygon. The derivative in $u$ has valuation $3$ since the first two derivative terms have valuations $17/4$ and $7/2$. All remaining differentiated terms have valuation at least two, including the addition error. Thus $v(\partial u)\ge-1$. Since $U^3=3/q$, the same bound holds for $\partial U$ and $v(U^3-1)=3/4$.

If $m\ge3$, the unit $1-X$ is $1\bmod 8$, so $\sigma\in\Q_2$. Choose $\eta=\pm1$ with $v(\sigma-\eta)=m-1$. For $u=q+\eta$ we have
\[
 u^3(u-4\eta)=C(u-\eta),\qquad C=8(\sigma-\eta),\quad v(C)=m+2.
\]
For $3\le m\le6$ all four roots have depth $r=(m+2)/4$. For $m\ge7$ three have $r=m/3$ and one has $r=2$, by the lower hull through the points $(0,m+2),(3,2),(4,0)$, omitting the middle point when above the chord. The derivative $4u^2(u-3\eta)-C$ has valuation $2+2r<m+2$. As $C$ is rational locally, $v(\partial C)\ge m+1$. Differentiating the equation gives
\[
 v(\partial u)\ge\min(m+1,1+3r)-(2+2r).
\]
Here $1+3r$ allows a loss of one on the coefficient $4\eta$, and the addition errors have valuation at least $\min(4r,2+3r,m+2)$. This gives $-1/2$ at $m=3$ and at least zero thereafter. The same lower bounds hold for $\partial U$ by $q=u-\eta$ and $U^3=3/q$, since $3$ is a unit. Since $v(q-3)\ge1$, we have $v(U^3-1)\ge1$.
Thus in every case one can use a short flag, even if a long one is closer. The cube roots of unity separate modulo 2. In the resulting integral chart the denominator is a unit and the coefficients are unramified. We obtain $(c,D)=(3/4,1),(1,1/2),(1,0)$ for $m=0,3,\ge4$, respectively.

When $m\ge7$, the unique root of depth two in each quartic lies in $\Q_2$ by uniqueness, and $v(u-4\eta)=m-4$. Hence $v(U^3-\eta)=m-4$. On these six unramified points use the nearest flags of both types, three each, with weights $(m-4)w_j$. Their gain is at least $(m-4)s$ in total by \eqref{tame}. The other eighteen retain $(1,0)$.

\subsection{The prime three}
Here write $m=v(X)$. Whenever $1-U$ is a unit, use weight zero at the line $(1,1)$, with
\[
 t=\frac{\zeta-\zeta^2U}{1-U}-1,\qquad
 v(t)\ge\tfrac12,\qquad v(\partial t)\ge\min(-1/2,1/2+v(\partial U)).
\]
Indeed the ratio is $\zeta^2+\rho/(1-U)$ and \eqref{tame} applies to $\rho,\zeta$.

If $X\equiv1\bmod 3$, then $v(\sigma)\ge1$ and the quartic gives $v(q)=1/4$. Its local field over $\Q_3$ is tame since its degree is at most eight and the ramification index is either four or eight. Use
\[
 q^4/3=1+2q^2+(8\sigma/3)q,\qquad U^3=q^3/(q^4/3).
\]
The unit on the left has first coefficient of depth at least $-3/4$, by \eqref{tame} for $q$ and the quadratic element $\sigma/3$. Also $3\vl(q)$ is integral. Hence $v(\vl(U))\ge-7/4$ and $v(U)=1/4$, giving $D=1$ on all rows.

Otherwise $\sigma$ is an unramified unit. Each quartic has three unit roots and one root of valuation one by its Newton polygon. At a unit root,
$qQ_\sigma'(q)=12(q^2+2\sigma q+1)$ for $Q_\sigma(q)=q^4-6q^2-8\sigma q-3$.
If $X\equiv-1\bmod3$, then $\sigma^2\equiv-1$ and $q^3\equiv-\sigma$, hence $q^2\equiv-1$. The derivative has valuation one, giving $v(\partial q)\ge-1$.
If $3\mid X$, the unit roots have $q^2\equiv1$. Put $Y=q^2-1$. Then $v(Y)=m/3$ and logarithmic differentiation of $Y^3(Y-8)=-64X(Y+1)$ gives
\[
 \left(\frac3Y+\frac9{(Y-8)(Y+1)}\right)\partial Y
 =\vl(X)+\text{an integral error}.
\]
Thus $v(\partial Y)\ge m/3-2\ge-1$, again giving $v(\partial q)\ge-1$.
In both cases $v(U)=1/3$ and $3\vl(U)=\vl(3)-\vl(q)$ modulo integral error. We may use $D=7/6$ on these eighteen rows.

At the remaining roots $z=q/3$ is an unramified unit, since
$27z^4-18z^2-8\sigma z-1=0$ reduces to a linear equation. If $X\equiv-1\bmod3$, then $z$ does not reduce to either sign and $U^3=1/z$ gives $v(\partial U)\ge-1$. Thus $D=1/2$ on these six rows.
If $3\mid X$, take $\eta=\pm1$ with $v(\sigma-\eta)=m$. Substitution of $\eta$ gives $v(z-\eta)=m$ by the unit derivative. A cube root of $1/z$ of the form $\eta(1+3h)$ exists in the unramified field, with $v(h)=m-2$, by solving $h+3h^2+3h^3=(\eta/z-1)/9$. All six points therefore lie in tame fields and have depth $m-1$ from their respective sixth roots. The three short rows have content $1/2$, the three long rows zero. By \eqref{contact} the contacts are $c_j=m-u_j$ with $u_0=3/2,u_1=1/2$.
Use weight $c_jw_j$. By \eqref{tame} the second-layer depth $c_j-1$ falls below $2c_j/3$ by at most $(1-c_j/3)_+$. Thus these rows contribute at least
\[
 3\sum_j c_jg_j-2\lambda+3/2,
 \qquad 3\sum_j(1-c_j/3)_+\le2 .
\]

\section{Integrated savings and numerical bounds}
At 2 the patterns $121,12,22,21$ have consecutive endpoints
$1,L/4,a,b/2,2$. At 3 the patterns $12,11,21$ have endpoints
$1,b/3,a,L/3$, followed by single slots. Define
\begin{align*}
 B&=6/R,\quad E=(24/R)(1/(2a)-1/b),\\
 T_*&=(24/R)(1/4-1/L)=443808/649213,\\
 J&=(24/R)\big(1/3-1/L-(1/b-1/(3a))/2\big).
\end{align*}
In Lemma \ref{joint}, a unit at frequency $ku$ contributes $du/(kRu^2)$ per row. Thus $B$ counts one unit at $2u$ on $[1,2)$ for all rows. A triple contributes two such highest-slot units towards $B$ and one more towards $T_*$. The additional $D$ on $22$ contributes $DE$. At 3 the mixed pairs each give one unit and $11$ gives half, yielding $J$. The total deficit at 3 is bounded by
\[
 \max\{24\lambda-J,\ 23\lambda+3(1.5\cdot.274+.5\cdot.118)-1.5-3J/4\}<6.678.
\]
Here $6/2+18\cdot7/6=24$ for the residue $-1$. In the divisible case only eighteen rows contribute to $J$, and $21\lambda+2\lambda=23\lambda$.

At 2 for $m\le6$ choose $w=.207$ for all rows. We have $bw<3/4$ and $Lw<1$. The order-one integral less the short flag charge gives, over all rows,
\[
 M_c=\frac{24}{R}\left[
 w\left(\tfrac12\log(aL/b)-S_0\right)
 -\mathbf1_{Lw>c}\left(w\log(Lw/c)+c/L-w\right)\right].
\]
For $D=0$ the triple loss $4uw$ and extra $22$ saving $uw$ integrate respectively to
$P=24w\log(L/4)/R$ and $Z=12w\log(b/(2a))/R$.
For $m\ge7$ use zero weight on the eighteen nonsimple rows. Since order two has normalized interval measure $\lambda$, the deficit bounds are as follows.
\[
\begin{array}{clc}
\toprule
 m &\text{bound}&\text{rounded up}\\
\midrule
0&24\lambda-B-E-T_*-M_{3/4}&.625\\
3&3s+12\lambda-B-E/2-T_*-M_1&.434\\
4,5,6&6s-B-T_*-M_1+P-Z&.569\\
\ge7&4s-3(B+T_*)/4&.458\\
\bottomrule
\end{array}
\]
Consequently \eqref{global} and $\sum_p v_p(X)\log p=\log X$ imply
\[
 (s-1)\log X\le (6+.626)\log2+(6+6.678)\log3+.018-24\cdot.3289 .
\]
The right side divided by $(s-1)\log2$ is less than $89.38$, contradicting $X>2^{90}$. The resulting global cutoff is $2^{90}$.

As a separate check, putting $w=0$ for $m\le6$ sets $M_c,P,Z$ to zero and gives a deficit below $1.544$. Above $2^{95}$ use $r<1000^{-9}$ and error $.013$. This gives $\log_2 X<94.8$ there, hence $X\le2^{95}$. Dropping $E$ as well gives a deficit below $2.81$ and, with error $.010$ above $2^{98}$, a global bound $2^{102.1}<10^{31}$.

\subsection{Reproducible constant calculations}
For clarity we give the evaluation of \eqref{g}. In reciprocal frequency write $l=1/L,\ m=1/b,\ n=1/a$. Put $\mathcal I=\{[l,1],[m,n]\}$, $F_0(t)=t\log t$ extended by zero, $\Gamma=\gamma+\log(2\pi)$, and
\[
 A(x,y)=\big(F_0(y)-F_0(x)-F_0(y-x)-(y-x)\Gamma\big)/2 .
\]
For one interval this is the same-side term of \cite[Section 2.1]{O}. By splitting into the three adjacent intervals, or polarizing the quadratic form on their indicators,
\[
 C_P=A(l,1)+A(m,n)+A(l,n)+A(m,1)-A(l,m)-A(n,1).
\]
Indeed the two final subtractions remove the extra diagonal terms on the outer pieces. Summing over ordered pairs $[x,y],[z,t]\in\mathcal I$ gives
\begin{align*}
 D_+&=\tfrac14\sum\big(F_0(y+t)-F_0(x+t)-F_0(y+z)+F_0(x+z)\big),\\
 \sum_p C_p^0&=\sum\ \sum_{q=p^i\in\{2,3,4\}}
 \log p\,\big(\min(y,t/q)-\max(x,z/q)\big)_+ .
\end{align*}
The first formula integrates $1/(u+v)$ in reciprocal variables, and the second counts all overlaps, including ratio four. The $g_j$ integrals split at crossings of the affine functions in $I_1,I_2$. On $[x,y]$ each affine piece $Az+B$ contributes $A\log(y/x)+B(1/x-1/y)$.

The scripts \texttt{global\_check.py} and \texttt{certify.py} use rational endpoints. Scale logarithm arguments by powers of two into $[1,2]$, use $u=1-1/x$ and sum $u^k/k$ through $k=85$ with remainder at most $u^{86}/(86(1-u))$. For $\pi$ use Machin's formula with six and seven alternating terms. For $N=2000$,
$H_N-\log N-\gamma$ lies between $1/(2N+2)$ and $1/(2N)$ by integrating tangent and secant bounds for $1/x$ on successive unit intervals. This yields
\[
 .2735861<g_0<.2735862,\quad .1170247<g_1<.1170248,\quad
 -.329455<\Phi<-.329454 .
\]
The local integrations are separately checked in \texttt{local.py}.

\section{Independent finite exclusion}
We searched through $2^{95}$ to cover both cutoffs. Every cube-full $X$ has a unique expression
\[
 X=A^3 B^4 C^5,\qquad B,C\ \text{squarefree},\qquad \gcd(B,C)=1 .
\]
Indeed from each exponent congruent to one or two modulo three subtract four or five respectively. The remainder is a nonnegative multiple of three. No restriction relates $A$ to $BC$.

On $(L_0,H]$ iterate $C^5\le H$ and $B^4\le H/C^5$ with these restrictions. For $K=B^4C^5$ take all $A$ strictly above $\lfloor(L_0/K)^{1/3}\rfloor$ through $\lfloor(H/K)^{1/3}\rfloor$. For $N=X-1$ choose the smallest integer $P$ with $P^5>H$. Reject a prime of order one among the primes up to $P$, removing complete prime powers otherwise. The odd residual has at most four prime factors counted with multiplicities. Thus it is powerful exactly when it is a square or a cube, since the only allowable nonempty partitions are $2,3,4,2+2$. This criterion is also used by \cite{J,C}.

Here are details of our implementation in \texttt{finite.cpp}.
For long intervals sieve by $KA^3\equiv1\pmod p$, retaining the largest sieving prime at each hit. For $p\mid K$ there is no hit. Otherwise the root is unique for $p=3$ or $p\equiv2\bmod3$ and follows by inverting cubing in the multiplicative group. For $p\equiv1\bmod3$ write $p-1=md$ with $d$ the full power of three. Choose $3h+1=m$ or $2m$, set $x=K^h$, and take $g$ of order $d$ by raising a noncube to $m$. Match $Kx^3$ against $g^{-3i}$ for $0\le i<d/3$. A match yields $xg^i$ and its two translates by cube roots of unity. A miss is checked by $K^{(p-1)/3}\ne1$. Root substitution and the order-three multiplier are checked at runtime. An unmarked $N$ is tested directly for square or cube. At a hit, $p^2\nmid N$ suffices to reject, otherwise trial division through this largest hit suffices.

For short intervals and rechecks remove 2 first, testing its order. For an odd trial prime write the current cofactor as $x+2^{48}y$, $0\le x,y<2^{48}$. Compute modulo $2^{64}$
\[
 z=x\lfloor 2^{64}/p\rfloor+y\lfloor2^{112}/p\rfloor .
\]
If $p$ divides the cofactor, the least nonnegative residue of $-z$ is below $2^{49}$ by the rounding error $<x+y$. Only these cases need exact division. The program refreshes both parts after removing a prime power. Unsigned 128-bit arithmetic covers products by testing bounds with quotients first. Floating root seeds are corrected by integer inequalities. The job partition and bounds are detailed in the accompanying finite audit.

The independent count in \texttt{finite\_count.cpp} splits by the smallest prime of $BC$. With primes indexed from zero and $F(t,j)$ allowing only indices at least $j$ in $BC$,
\[
 F(t,j)=\lfloor t^{1/3}\rfloor+
 \sum_{\substack{i\ge j,\ e\in\{4,5\}\\ p_i^e\le t}}
 F(\lfloor t/p_i^e\rfloor,i+1).
\]
Binary integer roots are used here. The search counts agree with $F(H,0)-F(L_0,0)$ in all four runs.
\[
\begin{array}{lrr}
\toprule
 (L_0,H]&\text{successors tested}&\text{powerful predecessors}\\
\midrule
 (1,2^{80}]&490\,297\,804&0\\
 (2^{80},2^{85}]&1\,071\,075\,433&0\\
 (2^{85},2^{90}]&3\,407\,082\,652&0\\
 (2^{90},2^{95}]&10\,832\,631\,384&0\\
\bottomrule
\end{array}
\]
The first three rows and the weighted comparison prove Theorem \ref{thm}. The last row also closes the zero-weight variant independently of the positive-weight refinement. Both deductions use the same spectral theorem and finite program.

\paragraph{Verification and disclosure.}
The computation uses C++17 with unsigned 128-bit integers and assertions enabled. Reproduction commands and checksums accompany this paper. OpenAI Codex developed the argument, implemented and ran the computations, checked the results and drafted the manuscript under the author's direction.

\appendix
\section{A sharper cutoff using nested kernels}
Take $L=5$, $a=1.476$, $b=3.596$, $w_0=.401$ and $w_1=.264$. The order patterns and overlapping prime powers remain the same up to null sets. Use the short weight $.2$ for $m=v_2(X)=0$ and $.267$ for $m\ge3$, except at the six simple points when $m\ge7$, where the previous scaled prescription applies. The new short weights satisfy $bw\le c$.

We claim a full saving of three on every triple. Write $x=2uw$ as before. At $m=0$ the endpoint argument works since $2x\le5/4$. For $m\ge3$ we have $2x\le3/2$. The actual short contact $C$ equals $v(q-3)$ since $U^3=3/q$ and $q$ is a unit. From $q=u'-\eta$ in the quartic computation, $v(u')>1$ and $v(3+\eta)$ is one or two. Thus either $C=1$ or $C\ge5/4$ for $m=3$, $C\ge3/2$ for $m\ge4$ in the deeper case. For $C>1$ use $C$ in the transfer bound, which only increases the endpoint baselines. At $d=D$ the saving is at least three. At $d=-x$ it is at least
\[
 2(D+x)+2\min(1,C-x)+\min(1,C-2x).
\]
If $C-x\ge1$ the last minimum is at least $1-x$. Otherwise the sum is $2D+3C-2x\ge3$.

For $C=1$, read the middle layers, then the lower endpoint and finally the upper one. The first three readings save at least $2(D-d)+2\min(1,1+d)\ge2$. Vanishing at the lower endpoint forces $v(\theta_0Y)\ge1-x/2\ge1/2$. Thus the other two evaluations of $Y$ have depth at least one. By the middle first equation and exact contact one, $v(\theta_1Z)\ge x$, hence $v(\theta_2Z)\ge\min(1,2x)$. The last pivot is at least
$x+\min(1,1-2x+\min(1,2x))=I_1(2x;1)+1$.
This proves the claim on a single sequence of kernels.

At 3 the loss $2\lambda$ can be replaced by $\lambda/2$. Indeed when $v_3(X)=3$ a simple short coordinate has the form $t=\rho^3u$ with $u$ a unit in a tame field of index two. Thus $\vl(t)=3\vl(\rho)+\vl(u)$ modulo integral error has depth at least $-1/2$, giving $v(\partial t)\ge1=2c_0/3$. In that case only the long rows cost $\lambda/6$ each. For order four only the short rows cost $\lambda/6$ each and for larger orders the loss vanishes.

With the new parameters, write $B'=B+T_*$ and use $M=M_{3/4}$ at weight $.2$ and $N=M_1$ at $.267$. We may omit the extra $22$ saving for $D=0$. The four dyadic deficits are at most
\[
 24\lambda-B'-E-M,\quad 3s+12\lambda-B'-E/2-N,\quad
 6s-B'-N,\quad 4s-3(B'+N)/4 .
\]
The two bounds at 3 are $24\lambda-J$ and
$21.5\lambda+3(1.5g_0+.5g_1)-1.5-3J/4$.
The rational check in \texttt{refined.py} gives $s=1.1638$ as a lower bound, $\Phi<-.2968$, and deficits below $-.21$ and $5.86$ respectively. For $X>2^{88}$, $r<580^{-9}$ gives error below $.021$. Substitution yields $\log_2X<87.56$, a contradiction.

For this cutoff we also ran the search of Section 6 with the last interval shortened to $(2^{85},2^{88}]$. This interval contains $1\,565\,926\,940$ cube-full integers. The total on $(1,2^{88}]$ is $3\,127\,300\,177$, in agreement with the prime-support count. None has a powerful predecessor. This is a separate check within the range of Section 6.


\begin{thebibliography}{9}
\bibitem{problem} T. F. Bloom, \href{https://www.erdosproblems.com/366}{\E{} problem 366}.
\bibitem{O} OpenAI, \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}{Absolute spectral height inequalities on the projective line}, 14 December 2026.
\bibitem{B} OpenAI, \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Beals-conjecture-and-primes-of-order-three-December-14-2026/paper.pdf}{Beal's conjecture and primes of order three}, 14 December 2026.
\bibitem{H} K. Z.-U. Hotta, \href{https://hexagonmath.org/2612.02415v1}{Beal's conjecture, Pillai's equation and the strong Fermat--Catalan conjecture}, Hexagon 2612.02415v1.
\bibitem{D} T. DeLise, \href{https://github.com/jefferythewind/erdos-366/tree/109329a2176dac7844a41f43a10c6ab80f1d5541}{A two-frequency estimate for \E{} problem 366}, version 2, revision 109329a.
\bibitem{A} Anonymous, \href{https://github.com/hangumm/erdos-366/tree/2097b32198755f02e6eb3a04a29b620bac7ff6a3}{Erdos Problem 366 Solved}, hangumm, revision 2097b32.
\bibitem{J} B. Jain, \href{https://doi.org/10.5281/zenodo.25139770}{Cube-full numbers with a powerful neighbour up to $10^{31}$}, \href{https://github.com/BhavJain07/open-problems-results/tree/96c49cfcace68f46eaf6119cbee754f3dd96fb5c/results/erdos-366}{code and logs}.
\bibitem{C} CameronBenT93, \href{https://github.com/CameronBenT93/erdos-366/tree/6a5cb1241048adfb1a416e944a39a04b922ff881}{Search for \E{} problem 366}, revision 6a5cb12.
\end{thebibliography}
\end{document}